\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks,pdfstartview={}]{hyperref}
\usepackage{url}
\usepackage{graphicx}
\usepackage{array}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}

\title[The staying beams at a fixed angle]{Perpendicular beams in right triangles: for all but countably many acute angles between
$\pi/(2m + 2)$ and $\pi/(2m + 1)$, exactly $m$ beams stay in the first pair of levels}
\author{Joshua Boorstein}
\email{josh.boorstein@outlook.com}
\urladdr{https://orcid.org/0009-0007-1291-2321}

\begin{document}
\begin{abstract}
Let $T$ be a right triangle with acute angle $\alpha = \pi/(2m + e)$, $m \ge 1$ an integer and $1 < e < 2$. The billiard
trajectories that leave the leg opposite $\alpha$ perpendicularly fall into beams. In the unfolding about the vertex of angle $\alpha$
each hit on the leg has a level, which counts the half-turns made by its incidence; we count the beams whose trajectories stay in the
first pair of levels. Their launches fill an explicit interval of the leg, and if $\cos 2\alpha$ is not algebraic of degree at most $m$
there are exactly $m$ of them, and they fill the first pair: every trajectory there that meets no vertex returns to the leg
perpendicularly. Some hypothesis is needed: at twelve algebraic angles with $m = 4$, members of an explicit family, exact computation
shows two beams and a periodic cylinder that never meets the leg perpendicularly. The proof follows Keane's argument for interval
exchanges, with nothing assumed about the angle beyond the degree condition. The first pair is an interval exchange with one exit, the
boundaries between beams go injectively to its $m - 1$ discontinuities, a missed discontinuity is an identity among the numbers
$\sin((2n + 1)\alpha)/\sin\alpha$, and a positivity argument excludes every such identity that holds formally. The same argument counts
the cells of every pair of levels.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
Let $T$ be a right triangle with acute angle $\alpha$. A billiard trajectory that leaves a leg perpendicularly and returns to it
perpendicularly is periodic. As in \cite[Definition~2.1]{BN}, a \emph{beam} of the leg $L_1$ opposite $\alpha$ is a maximal open
interval of launch points on which the sequence of sides hit by the trajectory leaving $L_1$ perpendicularly, up to its first
perpendicular return to $L_1$, is defined and constant; the beams partition $L_1$ up to a closed null set. Run backwards, the
trajectory from a return point is the reversed trajectory, so the return points of a beam form a beam, its partner, possibly itself:
a periodic strip of parallel trajectories meets $L_1$ perpendicularly in a beam and its partner. We write
\[ \alpha = \frac{\pi}{2m + e}, \qquad m \ge 1 \text{ an integer}, \quad e \in (0, 2), \]
so that $m$ is the first continued-fraction digit of $\pi/(2\alpha)$; we call $m$ the \emph{panel} and say that $\alpha$ lies in
panel $m$, in its \emph{upper half} if $e \in (1, 2)$, i.e.\ $\pi/(2m + 2) < \alpha < \pi/(2m + 1)$.

At a given angle, what is known about the partition is mostly whether it is finite: when $\alpha/\pi$ is irrational there are
infinitely many beams unless $4\cos^2\alpha$ is a unit of $\Z[4\cos^2\alpha]$ \cite{BN}, and near every angle $\pi/(2m)$ there are
irrational angles with finitely many \cite{FPA}. The beams themselves can be long and intricate, and the companion paper \cite{TGT}
describes some of them in closed form without counting them. Here we count exactly a natural part of the partition: the
\emph{staying} beams, whose trajectories use only the first pair of levels of the unfolding (Section~\ref{sec:setting}; the level of a hit
counts the half-turns made by its incidence, followed along the trajectory). For $e \in
(1, 2)$ their launches fill the interval $(U_{e - 1}, 1)$ of the leg, $U_x := \sin(x\alpha)/\sin\alpha$, the \emph{staying part}, and
all but finitely many of them return to the leg (Corollary~\ref{cor:panel}, Proposition~\ref{prop:cutcount}); the \emph{cells} of
the staying part, the maximal intervals of launches reflected in the same windows up to the return (Section~\ref{sec:count}), are
the staying beams.

\begin{theorem}\label{thm:main}
Let $m \ge 1$ and $\alpha = \pi/(2m + e)$.
\begin{enumerate}
\item If $e \in (1, 2)$ and $\cos 2\alpha$ is not algebraic of degree $\le m$, the staying part $(U_{e - 1}, 1)$ of the leg has exactly
$m$ cells: there are exactly $m$ staying beams \textup{(}Theorem~\ref{thm:count}\textup{)}.
\item More generally, for $m \ge 2$, $e$ generic at pair $M$ and $\cos 2\alpha$ not algebraic of degree $\le (M + 1)(m + 1) - 1$, the transit map of
pair $M$ has exactly $\lfloor (M + 1)(m + \frac e2)\rfloor - \lfloor M(m + \frac e2)\rfloor + 2$ cells
\textup{(}Proposition~\ref{prop:everypair}; at $M = 0$ these are the
$m$ cells of \textup{(1)} and two more,
Remark~\ref{rem:everypair}\textup{)}.
\end{enumerate}
\end{theorem}

The counts of \textup{(2)} are per pair and do not add up to a count of the leg: a launch crosses several pairs, and its cell is cut by
the transit cells of each. Some hypothesis on $\cos 2\alpha$ is needed: at a family of algebraic angles with $m = 4$, of the kind found in \cite{MirA}, exact
computation at twelve of them finds a periodic cylinder in the direction perpendicular to $L_1$ that lies in the first pair and never
meets $L_1$ perpendicularly, and the count drops to $2$ (Remark~\ref{rem:countexc}). For $m = 1$ there is nothing to exclude, and the staying part is a single beam at every $e \in (1, 2)$.
On the other half of the panel, $e \in (0, 1)$, the regions are more complicated. The leg launch enters the first pair at its other
gate, $e$, whose window reflects the moments below its centre $c_e > 0$ back into the pair, so the first pair is no longer an exchange
of two copies of one interval with one exit. Part (2) at $M = 0$ counts the transit cells there, those of the leg together with those
of the entries from pair $1$; the staying beams of that half are not treated here. Numerically the leg carries between $2$ and $m + 1$
cells, exactly one of which leaks to pair $1$, and their number varies irregularly with $e$: at $m = 8$ it is $2$ for $e < \frac12$, and
$3$, $8$, $3$, $4$, $7$ at $e = 0.55, 0.65, 0.75, 0.85, 0.95$ (Section~\ref{app:computer}).

\emph{Why count the staying beams.}
The \emph{mirror directions} of $T$ are the axes of the reflections in the group generated by the reflections in its sides. When
$\cos 2\alpha$ is transcendental every periodic path in a mirror direction meets a side at a right angle, and at a countable dense set
of algebraic angles some do not \cite[Theorems~A and~B]{MirA}. In the directions perpendicular to $L_1$, one class of mirror
directions, no periodic trajectory stays in the first pair without meeting $L_1$ perpendicularly, at every angle of the upper half of
a panel off $\mathcal E_m$, algebraic ones included (Corollary~\ref{cor:cylinder}). That needs only the rational independence of the
$u_n$ and the sign argument below, not the count. The count gives more. The staying beams fill the first pair, so every trajectory
there that meets no vertex returns to $L_1$ perpendicularly, periodic or not; and the staying part, of length $1 - U_{e - 1} \to 2 - e$
as $\alpha \to 0$, a fixed fraction of the leg, is cut into exactly $m$ beams, at angles where the whole partition is infinite, for
instance whenever $\cos 2\alpha$ is transcendental \cite{BN}. Part~(2) looks towards the limit: as $\alpha \to 0$
the pairs of levels become the rooms of the limit map of the partition \cite{TGII}, and part (2) counts the cells of each pair at a
fixed angle.

\subsection*{The idea}
In the unfolding a perpendicular trajectory is a sequence of reflections $p \mapsto c_\ell - p$ of its moment in \emph{windows}
$(U_{\ell - 1}, U_{\ell + 1})$ (Lemma~\ref{lem:window}). On the first pair these reflections form an interval exchange $F$ of two
copies of one interval, with one exit, the return to the leg (Lemma~\ref{lem:F}), and its discontinuities inside the interval are
$m - 1$ \emph{interior cuts} among the points $u_n := U_{2n + 1}$. The forward orbits of the two sides of a boundary between cells
first separate at an interior cut, and distinct boundaries separate at distinct cuts (Proposition~\ref{prop:cutcount}); so there are at
most $m$ cells, and fewer exactly when some cut is not reached from the leg, because its backward orbit meets another discontinuity
or never returns. Every point met along the way is an integer combination of $u_0, \dots, u_m$, and these are linearly independent
over $\Q$ unless $\cos 2\alpha$ is algebraic of degree $\le m$ (Lemma~\ref{lem:alg}). Off that countable set both failures are
identities among the symbols $u_n$, and they are excluded by the signs of the displacements (Lemma~\ref{lem:chain}), which come from
the interleaving $u_m < u_0 < u_{m - 1} < u_1 < \cdots$ of the cuts of the two copies.

What makes $F$ an exchange of a bounded interval is that the windows close up. On the first pair the labels lie on two lattices,
$2\Z$ and $e + 2\Z$; the admissible windows of each lattice tile an interval, and the two tilings end at the same point $u_j$, because
$(2m + e)\alpha = \pi$ (Lemma~\ref{lem:odd}). On every pair of levels the two tilings again end at one point (Lemma~\ref{lem:top}), now
because the gates are generated by the rotation by $e$, so that $\frac12(a + b) \equiv \frac e2 \pmod 1$, and the last windows of the
two lattices meet where $\cos$ vanishes, at the angle $\frac\pi2$; this closes the system of every pair and gives part (2). Figure~\ref{fig:partitions} shows the two partitions at pair $0$ and the cells, and Figure~\ref{fig:beams} the beams in the triangle. The companion
paper \cite{TGT} organises the same reflections into a staircase interval exchange, to describe the partition cell by cell; nothing
here depends on that description.

\subsection*{Relation to other work}
For perpendicular trajectories in right triangles the level structure is in print: beams split at the levels \cite{CHK}, the pieces
crossing a level have widths bounded by sines \cite{GT96, ST01}, and on level $0$ the returning subintervals define a partially
defined interval exchange with exits \cite{Tro05}; there the levels are those of the unfolding into rhombi, numbered by the rotations
by $2\alpha$. The map $F$ plays that role for the first pair of levels of the unfolding used here. Troubetzkoy
also counts beams exactly: the boundaries of the beams of a band of levels are pull-backs of the vertices between them
\cite[Lemma~7]{Tro05}, and in a direction without generalized diagonals the band between levels $0$ and $N$ carries exactly $N + 1$
beams \cite[Proposition~11]{Tro05}; as his directions differ from ours (see below), the counts are not comparable.
Proposition~\ref{prop:cutcount} is the same injection, which is also the classical bound for an
induced interval exchange, at most $r + 2$ intervals for $r$ exchanged \cite[\S2]{Bos88}. Theorem~\ref{thm:count} is an exact count in
a direction perpendicular to a leg (Troubetzkoy's perpendicular directions are those perpendicular to the other leg), where the
connections that would lower the count are not assumed absent but excluded, off a countable set of angles.

For an interval exchange with irreducible permutation and rationally independent lengths, Keane's condition holds \cite{Kea75}: no
orbit connects two discontinuities. The proof has two steps \cite[Proposition~3.2]{Via06}: a connection gives an integer relation
among the lengths, which independence makes formal, and the combinatorics excludes a formal one. Such a connection is one of the two
ways the count drops here, and the lengths of $F$ are not independent: they are integer combinations of the $m + 1$ numbers $u_n$,
all functions of the one parameter $\alpha$. Lemma~\ref{lem:alg} supplies the first step and Lemma~\ref{lem:chain} the second. Exchanges
whose lengths depend on one parameter have been treated in rank two \cite{Bos88}, where the connections are located by an algorithm
whose bounds depend on the parameter; here the rank is $m + 1$, and the coefficient signs alone exclude them.

\emph{Organisation.} Section~\ref{sec:setting} sets up the unfolding, the windows and the pairs of levels; Section~\ref{sec:closed} treats
the first pair; Section~\ref{sec:count} proves part (1) of Theorem~\ref{thm:main}; Section~\ref{sec:everypair} closes the system of every pair
(Lemma~\ref{lem:top}) and proves part (2); Section~\ref{app:computer} describes the computations behind the measured statements. Section~\ref{sec:setting}
recalls the setting of \cite{FPA, FPC}; the companion \cite{TGT} uses the same.

\section{The setting}\label{sec:setting}

\subsection*{The unfolding}
We use the unfolding of \cite[\S3]{FPA}, recalled in \cite[\S2]{FPC}. Unfold $T$ across the hypotenuse and the leg $L_2$ only; the
copies of $T$ fill the sectors $[j\alpha, (j + 1)\alpha]$ about the acute vertex $O$, and the copies of $L_1$ are the segments
$S_k$, tangent at distance $\cot\alpha$ from $O$ to the circle of radius $\cot\alpha$, with offsets $t \in [-1, 1]$. A trajectory
leaving $L_1$ perpendicularly at height $s \in (0, 1)$ is a straight billiard trajectory in this polygon, and it returns to $L_1$
perpendicularly exactly when it hits some $S_k$ perpendicularly. Along it the \emph{moment} $p$ (the signed distance of the line
from $O$) is constant between hits, $p_0 = s$, and at the $\nu$-th hit, with incidence $\psi_\nu$,
\begin{equation}\label{eq:recursion}
p_\nu = -p_{\nu - 1} + 2\cot\alpha\,\sin\psi_\nu, \qquad t_\nu = \frac{p_\nu - p_{\nu - 1}}{2\cos\psi_\nu}.
\end{equation}
If a hit on $S_k$ is followed by a hit on $S_{k'}$, we call $\Delta := k' - k$ the \emph{side step}; the incidences satisfy $\psi' \equiv \pi -
2\Delta\alpha - \psi \pmod{2\pi}$ \cite[\S2]{FPC}. Write $\Delta = g(m + \delta)$ with $g = \pm 1$, the sign of the step, and $\delta \in \Z$.
Since $2m\alpha = \pi - e\alpha$, starting from $\psi_0 = 0$ at the launch every incidence has the form $\psi = k_0\pi + (k_1 e + k_2)\alpha$
with $k_i \in \Z$, and a step acts by
\begin{equation}\label{eq:steprule}
k_0' = 1 - g - k_0, \qquad k_1' = g - k_1, \qquad k_2' = -k_2 - 2g\delta
\end{equation}
\cite[\S3]{FPC}; so $k_0$ and $k_2$ stay even. We call $k_1 e + k_2$ the \emph{label} of the hit and $|k_1|$ its \emph{level}; by
$k_1' = g - k_1$, consecutive hits lie at adjacent levels.
The level counts half-turns. The rule \eqref{eq:steprule} is the relation $\psi' = \pi - 2\Delta\alpha - \psi$ without reduction mod
$2\pi$, so $\psi$ is the incidence followed continuously along the trajectory; and $k_0' + k_1' = 1 - (k_0 + k_1)$, so $N := k_0 + k_1$ is
the parity of the index of the hit. Hence $\psi = (N - k_1)\pi + \ell\alpha$ for a hit of label $\ell$, and when $|\ell|\alpha < \frac\pi2$,
\[ k_1 = N - \operatorname{round}(\psi/\pi): \]
the level is the number of half-turns made by the continued incidence, once the alternating $\pi$ is removed.

\begin{lemma}[Windows]\label{lem:window}
Let a hit have label $\ell$ with $\cos(\ell\alpha) > 0$, and put $c_\ell := 2\cos\alpha\, U_\ell = U_{\ell + 1} + U_{\ell - 1}$.
Then $|t_\nu| < 1$ if and only if $p_{\nu - 1} \in (U_{\ell - 1}, U_{\ell + 1})$, and then $p_\nu = c_\ell - p_{\nu - 1}$, which lies
in the same window.
\end{lemma}

\begin{proof}
$2\cot\alpha\sin(\ell\alpha) = c_\ell$, so $p_\nu = c_\ell - p_{\nu - 1}$ and $t_\nu = (c_\ell - 2p_{\nu - 1})/(2\cos\ell\alpha)$.
Since $U_{\ell \pm 1} = \cos\alpha\, U_\ell \pm \cos(\ell\alpha)$, the condition $|t_\nu| < 1$ reads $U_{\ell - 1} < p_{\nu - 1} <
U_{\ell + 1}$, and the reflection $p \mapsto c_\ell - p$ maps this window onto itself.
\end{proof}

So a trajectory is a sequence of reflections in windows; the step at a hit continues in the direction of the sign of the moment.
Figure~\ref{fig:unfold} shows the unfolding and two windows.
\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig_unfold.pdf}
\caption{Left: the unfolding at $m = 3$, $e = 1.4$, about the acute vertex $O$: the rays $j\alpha$, the circle of radius $\cot\alpha$
and the copies $S_0, \dots, S_5$ of $L_1$ tangent to it; the trajectory launched perpendicularly from $S_0$ at height $s = 0.62$ meets
$S_3$ and then $S_5$ (its first two hits; as $2m + e$ is not an integer, a turn about $O$ does not bring a copy back to itself, so the copies lie on a
cover of the plane branched at $O$). Right: the moment
axis with the window $(U_{\ell - 1}, U_{\ell + 1})$ of each hit's label, centre $c_\ell/2$ marked, and the reflection $p \mapsto c_\ell - p$
of Lemma~\ref{lem:window}; the labels are $e$ and $2$, those of pair $0$.}\label{fig:unfold}
\end{figure}
A label is \emph{admissible} if $\ell\alpha < \pi/2$, i.e.\ $\ell < m + e/2$; in a visit to a pair of levels a hit is a reflection in
the admissible window of its lattice containing the moment.
\begin{equation}\label{eq:sign}
U_x - U_{x'} = \frac{2\cos\bigl(\frac{x + x'}{2}\alpha\bigr)\sin\bigl(\frac{x - x'}{2}\alpha\bigr)}{\sin\alpha},
\end{equation}
by which the sign of every difference of $U$'s used below is the sign of one cosine (the sine factor is positive in every use).

\emph{Return.} In general the trajectory from $s$ returns to $L_1$ for every $s$ off a closed null set \cite{CHK, ST01, Bos92, VGS92}.
We do not use this: the staying launches return off a finite set by Proposition~\ref{prop:cutcount}, and the entries of a pair exit off
a finite set by Proposition~\ref{prop:everypair}.

\subsection*{Pairs of levels and gates}
Write $r(y)$ for the representative of $y \bmod 2$ in $(-1, 1)$. Along a trajectory, a \emph{visit to pair $M$} is a maximal run
of hits at levels $M$ and $M + 1$. In a visit the direction in which a hit stays in the pair is constant, $\sigma = \pm 1$, and we
use the \emph{signed label} $\sigma(k_1 e + k_2)$, again written $\ell$. The \emph{gates} of pair $M$ are
\[ a_M := -r(Me), \qquad b_M := r((M + 1)e) = -a_{M + 1}, \]
so that $M \mapsto a_M$ is the orbit of the rotation by $-e$ on $\R/2\Z$; here and below $\N = \{0, 1, 2, \dots\}$.

In words: by $k_1' = g - k_1$ the hits of a visit alternate between the two levels of the pair, so their labels alternate between two
classes mod $2$, two lattices; each hit reflects the moment in the window of its label that contains it (Lemma~\ref{lem:window}); and
the moment can become non-positive only in a window containing $0$, which is the window of a gate. The lemma makes this precise.

\begin{lemma}[Gates]\label{lem:gate}
In a visit to pair $M$ every signed label lies in $(a_M + 2\N) \cup (b_M + 2\N)$, those at level $M$ in the first set and those at
level $M + 1$ in the second. The visit enters at $\ell = a_M$ from pair $M - 1$ or at $\ell = b_M$ from pair $M + 1$, and it ends at
the first non-positive moment, which lies in the window of $a_M$ \textup{(}and passes to pair $M - 1$ with $p \mapsto -p$\textup{)}
or of $b_M$ \textup{(}and passes to pair $M + 1$ with $p \mapsto -p$\textup{)}. For $M = 0$ an exit through $a_0 = 0$ is the
return to the leg.
\end{lemma}

\begin{proof}
In a visit with $M \ge 1$ the hits at level $M$ have $k_1 = \eta M$ and those at level $M + 1$ have $k_1 = -\eta(M + 1)$ for one
$\eta = \pm 1$: by \eqref{eq:steprule}, a step from $k_1 = \eta M$ to level $M + 1$ has $g - \eta M = \pm(M + 1)$, so $g = -\eta$ and $k_1' =
-\eta(M + 1)$, and the step back to level $M$ again has $g = -\eta$; so $\sigma$ is constant, and the signed labels are
$\equiv -Me$, resp.\ $\equiv (M + 1)e \pmod 2$. A non-positive moment and the positive moment it was reflected from lie in one
window (Lemma~\ref{lem:window}), which therefore contains $0$: its centre has $|\ell| < 1$, and each class mod $2$ has exactly one
representative there, the gate. A window centred at $\ell \le -1$ contains no positive moment, so no label of the visit lies below
its gate, and the entry label of a visit is the exit gate of the previous one. At the shared level the two pairs stay in opposite
directions, so $\sigma$ changes sign across a gate and $b_M = -a_{M + 1}$. For $M = 0$ both directions stay from level $0$, but a
non-positive moment at level $0$ lies in the window of $\ell = 0$, and $c_0 = 0$ makes that hit perpendicular: the return.
\end{proof}

\section{The first pair}\label{sec:closed}

By Lemma~\ref{lem:gate} a visit to pair $M$ is a run of the following system, with $a$, $b$ its two gates.

\begin{definition}[The pair system]\label{def:pair}
The system $\mathcal W(a, b)$, symmetric in its two gates, reflects alternately in windows of the lattices $a + 2\N$ and $b + 2\N$,
each time in the admissible window of the other lattice that contains the current moment, and stops at the first non-positive moment fed to a reflection, the \emph{exit};
by Lemma~\ref{lem:gate} this happens in the window of $a$ or of $b$, an exit \emph{at} $a$ or $b$. An \emph{arrival at $a$} is a
moment $p > 0$ just reflected in the window of $a$; an \emph{entry at a gate $\gamma$} is a moment $p$ handed over by the neighbouring
pair, read as just reflected in the window of $\gamma$.
\end{definition}

From here to the end of Section~\ref{sec:count}, $e \in (1, 2)$ and $m \ge 1$. Put $j := \lfloor m/2\rfloor$, $j_b := m - 1 - j = \lfloor
(m - 1)/2\rfloor$, and
\[ u_n := U_{2n + 1} = \frac{\sin((2n + 1)\alpha)}{\sin\alpha}, \qquad v_n := u_{n - 1} + u_n, \]
for $-1 \le n \le m$, resp.\ $0 \le n \le m$ (so $u_{-1} = -1$, $u_0 = 1$, $v_0 = 0$).

\begin{lemma}[Odd harmonics]\label{lem:odd}
The gates of pair $0$ are $a = 0$ and $b = e - 2$. The admissible labels of the lattice $2\N$ are $2h$, $0 \le h \le j$, with windows
$E_h := (u_{h - 1}, u_h)$ and centres $c_{2h} = v_h$; those of the lattice $e - 2 + 2\N$ are $e - 2$, with window $(U_{e - 3}, u_m)$, and
$e + 2h$, $0 \le h \le j_b$, with windows $O_h := (u_{m - h}, u_{m - h - 1})$ and centres $c_{e + 2h} = v_{m - h}$. The points $u_0, \dots,
u_m$ are ordered as
\begin{equation}\label{eq:interleave}
u_m < u_0 < u_{m - 1} < u_1 < u_{m - 2} < u_2 < \cdots,
\end{equation}
ending with $u_j$. So the admissible windows of each lattice tile an interval, $(-1, u_j)$, resp.\ $(U_{e - 3}, u_j)$, with the same
top $u_j$; and on $L := (u_m, u_j)$ the windows $O_0, \dots, O_{j_b}$ form one partition, and $(u_m, u_0) \subset E_0$ together with
$E_1, \dots, E_j$ form another.
\end{lemma}

\begin{proof}
The gates are $a_0 = -r(0) = 0$ and $b_0 = r(e) = e - 2$. With $\frac\pi2 = (m + \frac e2)\alpha$ and $\frac e2 \in (\frac12, 1)$, the
label $2h$ is admissible iff $2h < m + \frac e2$, i.e.\ $h \le j$; the label $e + 2h$ iff $2h < m - \frac e2$, i.e.\ $2h \le m - 1$, i.e.\
$h \le j_b$; and $e - 2 < 0$ is admissible. The window of $\ell$ is $(U_{\ell - 1}, U_{\ell + 1})$, with centre $c_\ell = U_{\ell + 1} +
U_{\ell - 1}$. Now $U_{2h \pm 1} = u_h, u_{h - 1}$, and $(2m + e)\alpha = \pi$ gives $U_{e + x} = U_{2m - x}$, so $U_{e + 2h + 1} = u_{m - h - 1}$,
$U_{e + 2h - 1} = u_{m - h}$ and $U_{e - 1} = u_m$; this gives the windows and centres. For the order, write $u_{m - i} = \sin((e - 1 +
2i)\alpha)/\sin\alpha$ ($0 \le i < m - j$), and $u_i = \sin((2i + 1)\alpha)/\sin\alpha$ ($0 \le i \le j$) except that for even $m$ we write
$u_j = \sin((m + e - 1)\alpha)/\sin\alpha$. All these angles lie in $(0, \frac\pi2)$, since $\frac\pi2 = (m + \frac e2)\alpha$, so the order of
the $u$'s is that of the angles, $e - 1 < 1 < e + 1 < 3 < e + 3 < \cdots$ (in units of $\alpha$; recall $0 < e - 1 < 1$), and the largest
is that of $u_j$. Since $j_b = m - 1 - j$, the top of $O_{j_b}$ is $u_{m - j_b - 1} = u_j$, the top of $E_j$; and $U_{e - 3} < 0$, as
$|e - 2| < 1$.
\end{proof}

The two tilings end at one point because $(2m + e)\alpha = \pi$. On every pair of levels they again end at one point, for a less
direct reason (Lemma~\ref{lem:top}, Section~\ref{sec:everypair}).

\begin{corollary}[Pair $0$]\label{cor:panel}
The leg launch $s$ is an arrival at $a = 0$ with $p = s$. A launch $s < U_{e - 1} = u_m$ leaves pair $0$ at once. A launch $s \in
(u_m, 1)$ never leaves pair $0$: every moment of its orbit fed to the lattice $e - 2 + 2\N$ lies in $(u_m, u_j)$, and the orbit ends,
if it ends, at an exit at $a = 0$, which is its return to the leg.
\end{corollary}

\begin{proof}
A launch $s$ is a positive moment in the window $(-1, 1)$ of $a = 0$, and it is next reflected in the admissible window of the
lattice $e - 2 + 2\N$ containing it (Lemma~\ref{lem:odd}; $s < 1 \le u_j$). If $s < u_m$ this is the window of $b = e - 2$, and $c_b - s
< 0$, since $c_b = U_{e - 1} + U_{e - 3} = U_{e - 1} - U_{3 - e} < 0$ (as $0 < (e - 1)\alpha < (3 - e)\alpha < \pi - (e - 1)\alpha$): an exit at
$b$. Otherwise follow the orbit. A moment $p \in (u_m, u_j)$ fed to the lattice of $b$ lies in some $O_h$, which its reflection maps
onto itself (Lemma~\ref{lem:window}), so the next moment $q$ lies in $O_h \subset L$. Fed to the lattice of $a$, $q$ lies in $E_0 =
(-1, 1)$ only if $q < u_0 = 1$, and is then reflected to $-q < 0$, an exit at $a$; otherwise it lies in some $E_h$, $h \ge 1$, which is
mapped onto itself, so the next moment fed to the lattice of $b$ lies in $E_h \subset (u_0, u_j) \subset L$. So every moment fed to the
lattice of $b$ lies in $(u_m, u_j)$ (at a partition point only for a hit at a vertex), there is no exit at $b$, and an exit at $a_0 =
0$ is the return (Lemma~\ref{lem:gate}).
\end{proof}

\section{The count}\label{sec:count}
Throughout this section $e \in (1, 2)$ and $m \ge 1$. By Corollary~\ref{cor:panel} a launch $s$ in the \emph{staying part}
$(U_{e - 1}, 1)$ of the leg never leaves pair $0$, and returns to the leg at its first reflection in the window of the label $0$, if it
has one. A \emph{cell} is a
maximal open interval of the staying part on which the sequence of windows reflected in up to the return is constant. We count
the cells.
The cells are the staying beams. Between two hits on $L_1$ the trajectory crosses the rays of the unfolding, copies of the hypotenuse
and of $L_2$ alternately, $|\Delta|$ of them in the direction $g$; so the sequence of sides hit and the sequence of side steps determine
each other. By \eqref{eq:steprule}, started at $(k_0, k_1, k_2) = (0, 0, 0)$, the side steps and the triples of the hits determine each
other. In pair $0$ the window of a hit fixes its signed label and its level, hence its triple, since $\sigma$ is the same for all
staying launches (all enter at $a = 0$, Corollary~\ref{cor:panel}).

\subsection{The staying system}
The windows of the first partition carry the labels $e + 2h$, those of the second the labels $2h$. Since $c_0 = 0$, a reflection in
$E_0$ is the return. We call $u_0, \dots, u_{j - 1}$ the \emph{$E$-cuts} and $u_{j + 1}, \dots, u_{m - 1}$ the \emph{$O$-cuts}: these are the
$m - 1$ \emph{interior cuts}, the partition points inside $L$ ($u_0$ is the boundary of the return window).

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig_partitions.pdf}
\caption{The two partitions of $L = (u_m, u_j)$ at pair $0$, for $m = 4$, $e = 1.1$, to scale. Stage $O$: the windows $O_0$, $O_1$,
with labels $e$, $e + 2$; stage $E$: the return part $(u_m, u_0)$ of the window of $0$, and $E_1$, $E_2$, with labels $2$, $4$. The
dotted lines are the three interior cuts $u_0$, $u_1$ \textup{(}$E$-cuts\textup{)} and $u_3$ \textup{(}$O$-cut\textup{)}, interleaved as
in \eqref{eq:interleave}. The launch interval $I = (u_m, u_0)$ is cut into the four cells $C_1, \dots, C_4$ of
Theorem~\ref{thm:count}, shown again magnified; each of the three boundaries is carried by $F$ to one interior cut.}\label{fig:partitions}
\end{figure}

\begin{lemma}[The staying system]\label{lem:F}
Let $\mathcal D := L \times \{O, E\}$, the \emph{stages}, and define $F : \mathcal D \to \mathcal D$ off the cuts by
\[ F(p, O) = (v_{m - h} - p, E) \quad (p \in O_h), \]
\[ F(p, E) = (v_h - p, O) \ \ (p \in E_h,\ h \ge 1), \qquad F(p, E) = (p, O) \ \ (u_m < p < u_0). \]
Then $F$ is a bijection of $\mathcal D$ \textup{(}off the cuts\textup{)} preserving Lebesgue measure, each piece mapped by an isometry onto
itself at the other stage. The trajectory of a staying launch $s$ is the $F$-orbit of $(s, O)$ until its first return to $I := (u_m,
u_0) \times \{O\}$, and that return is the return to the leg.
\end{lemma}

\begin{proof}
Each window is mapped onto itself by its reflection (Lemma~\ref{lem:window}), and the last rule is the identity of $(u_m, u_0)$; so
each stage map is a bijection of $L$ off the partition points. By Corollary~\ref{cor:panel} a staying launch is an arrival at
$a = 0$ with $p = s \in (u_m, u_0) \subset O_0$, and by Corollary~\ref{cor:panel} and its proof its orbit reflects alternately
in an $O$-window and in an $E$-window of Lemma~\ref{lem:odd}, all admissible, until a reflection in $E_0$, the window of $a = 0$, which
returns it to the leg; the values of Lemma~\ref{lem:odd} make these reflections the first two rules. The third rule closes the
return onto the launch arc; $I$ is entered only through it, since the images of $E_1, \dots, E_j$ lie in $(u_0, u_j)$.
\end{proof}

\subsection{The cut count}
For a boundary $\beta$ of a cell, the orbits of the two sides of $\beta$ reflect in the same windows up to a first step at which they
lie on the two sides of an interior cut $\zeta$; we call $\zeta$ the \emph{divergence cut} of $\beta$.

\begin{proposition}[Closure and the cut count]\label{prop:cutcount}
For every $e \in (1, 2)$ and $m \ge 1$:
\begin{enumerate}
\item every staying launch off a finite set returns to the leg, and never leaves pair $0$;
\item distinct cell boundaries have distinct divergence cuts, so the number of cells is $m - \kappa$, where $\kappa$ is the number of
interior cuts that are not the divergence cut of any boundary; in particular there are at most $m$ cells.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Pair $0$ is never left by Corollary~\ref{cor:panel}. Since $F$ preserves the finite measure of $\mathcal D$, almost every point of $I$
returns to $I$ (Poincar\'e). Let $S \subset I$ be the set of first backward entries into $I$ of the interior cuts, a finite set. On a
component of $I \setminus S$ every iterate of $F$ is continuous until the first return: if an image of the component contained a cut
before returning, the backward orbit of that cut would enter $I$ first inside the component. So each component returns as a whole,
and since almost every point returns, each component does.

(2) Let $\beta \ne \beta'$ be boundaries with the same divergence cut $\zeta$, reached at steps $i \le i'$. Near $\beta$ and near $\beta'$ the
maps $F^i$ and $F^{i'}$ are isometries carrying a two-sided neighbourhood onto a two-sided neighbourhood of $\zeta$. If $i = i'$ this
contradicts the injectivity of $F^i$. If $i < i'$, injectivity of $F^{i}$ puts $F^{i' - i}(\beta')$ at $\beta$, so the orbit of $\beta'$ re-enters $I$ before reaching
$\zeta$; but $I$ is entered only through the return, after which the orbit is that of a new launch. So boundaries inject into the $m -
1$ interior cuts. Conversely an open interval between consecutive boundaries meets no cut before returning, so it moves as one
isometric image; by (1) it returns, and it is one cell. Hence the number of cells is $\#\{\text{boundaries}\} + 1 = m - \kappa$.
\end{proof}

Figure~\ref{fig:chains} shows the injection at $m = 4$, $e = 1.1$.
\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig_chains.pdf}
\caption{Proposition~\ref{prop:cutcount}(2) at $m = 4$, $e = 1.1$: the backward $F$-orbit of each interior cut ($u_0$, $u_1$ at stage $E$,
$u_3$ at stage $O$), alternating between the stages, until it enters $I$ (shaded at stage $O$) at a cell boundary of
Table~\ref{tab:cells}; distinct cuts give distinct boundaries. Windows and cuts as in Figure~\ref{fig:partitions}.}\label{fig:chains}
\end{figure}

\subsection{No formal coincidences}
Write $V := \bigoplus_{n = 0}^m \Z u_n$ for the free abelian group on the symbols $u_n$; every cut, every centre $v_n$, and every point of
an orbit started at a cut, is an element of $V$ in an evident way, and \emph{formally} refers to identities in $V$.

\begin{lemma}[The exceptional set]\label{lem:alg}
The numbers $u_0, \dots, u_N$ are linearly dependent over $\Q$ if and only if $\cos 2\alpha$ is algebraic of degree at most $N$. The set
$\mathcal E_m$ of $e \in (1, 2)$ at which $\cos 2\alpha$ is algebraic of degree $\le m$ is countable.
\end{lemma}

\begin{proof}
$u_n = 1 + 2\sum_{k = 1}^n \cos(2k\alpha) = 1 + 2\sum_{k = 1}^n T_k(y)$ with $y := \cos 2\alpha$ and $T_k$ the Chebyshev polynomials, a polynomial
in $y$ of degree $n$ with leading coefficient $2^n$. So $u_0, \dots, u_N$ are a basis of the polynomials of degree $\le N$ over $\Q$,
evaluated at $y$, and a non-trivial rational relation is a non-zero rational polynomial of degree $\le N$ vanishing at $y$. The map
$e \mapsto \cos(2\pi/(2m + e))$ is injective and there are countably many algebraic numbers.
\end{proof}

A \emph{chain} is a sequence of $\ge 1$ consecutive applications of the first two rules of $F$ (no return), starting at a point
$u_n$ at either stage and ending at an interior cut at its own stage.

\begin{lemma}[Positivity; no formal chain]\label{lem:chain}
\textup{(i)} Two consecutive steps from stage $O$ move $p$ to $p + v_K - v_J$ with $1 \le K \le j < J \le m$; after $r$ such round trips the
displacement has coefficients $\ge 0$ on $u_0, \dots, u_{j - 1}$, $\le 0$ on $u_{j + 1}, \dots, u_m$, and is formally $0$ only for $r = 0$; the
same holds from stage $E$ with the roles exchanged. \textup{(ii)} For no chain is the value of its last point, computed in $V$ from
its start $u_n$ along its steps, equal to its end cut $u_c$ in $V$.
\end{lemma}

\begin{proof}
(i) The step at stage $O$ uses $v_J$ with $J = m - h \in [j + 1, m]$ ($h \le j_b$), the step at stage $E$ uses $v_K$, $K \in [1, j]$, and
$p \mapsto v_K - (v_J - p)$. Now $v_K$ is supported on $\{K - 1, K\} \subset [0, j]$ and $v_J$ on $\{J - 1, J\} \subset [j, m]$, so the
coefficient on $u_n$, $n \le j - 1$, of $\sum_i (v_{K_i} - v_{J_i})$ is $\#\{K_i = n\} + \#\{K_i = n + 1\}$, and these sum to at least $r$.

(ii) Let the chain start at $u_{n_0}$ and take $r$ round trips, plus possibly one more step; we compare the computed value with the end
cut. There are four cases.
\emph{Stage $O$ to an $O$-cut $u_c$:} $u_{n_0} + \sum(v_{K_i} - v_{J_i}) = u_c$ with $r \ge 1$; the coefficients on $[0, j - 1]$ sum to $\ge r$ on
the left and to $0$ on the right. \emph{Stage $O$ to an $E$-cut $u_s$:} $v_{J'} + \sum v_{J_i} = u_{n_0} + u_s + \sum v_{K_i}$; the coefficient
on $u_s$, $s \le j - 1$, is $0$ on the left and $\ge 1$ on the right. \emph{Stage $E$ to an $E$-cut $u_{s'}$:} $u_{n_0} + \sum(v_{J_i} - v_{K_i})
= u_{s'}$ with $r \ge 1$; each $J_i \ge j + 1$ contributes $+1$ on $[j + 1, m]$, so the coefficients there sum to $\ge r$ on the left and to
$0$ on the right. \emph{Stage $E$ to an $O$-cut $u_c$:} $v_{K'} + \sum v_{K_i} = u_{n_0} + u_c + \sum v_{J_i}$; the coefficient on $u_c$, $c \ge
j + 1$, is $0$ on the left and $\ge 1$ on the right.
\end{proof}

\begin{theorem}[The count]\label{thm:count}
Let $m \ge 1$ and $e \in (1, 2) \setminus \mathcal E_m$, i.e.\ $\cos 2\alpha$ is not algebraic of degree $\le m$. Then the staying part of the
leg has exactly $m$ cells, and the staying beams fill the first pair: every point of $\mathcal D$ off a finite set lies on the trajectory of a staying launch.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:alg}, two elements of $V$ are equal as numbers only if they are equal formally. Let $\mathcal O$ be the union of the
images $F^i(C)$, $0 \le i <$ the return time, over the cells $C$. By Proposition~\ref{prop:cutcount}(1) it is a finite union of open
intervals with $F(\mathcal O) = \mathcal O$ up to finitely many points, and it contains $I$ and $(u_m, u_0) \times \{E\}$ up to finitely many
points; so $\mathcal K := \mathcal D \setminus \mathcal O$ is a finite union of closed intervals and points.

\emph{$\mathcal K$ is finite.} Suppose $W := \operatorname{int}\mathcal K \ne \emptyset$. It avoids $(u_m, u_0)$ at both stages, so it has an
endpoint in the open interval $L$; let $\mathcal P$ be the finite set of such endpoints. If $p \in \mathcal P$ is not a partition point of
the partition applied to it, then $F(p) \in \mathcal P$, as $F$ is an isometry near $p$ and $W$ and its complement are invariant. The
forward orbit of $p$ cannot repeat, since a repeat would be a numerical, hence formal, zero displacement, excluded by
Lemma~\ref{lem:chain}(i) (the orbit does not use the return, as $W$ avoids it). So it reaches a partition point inside $L$, an interior
cut. Run backwards from $p$ in the same way: as $F$ maps each window onto itself, $F^{-1}$ is discontinuous only at the partition
points, so the backward orbit, which also stays in $\mathcal P$ and cannot repeat, reaches a point $u_n$. Together the two pieces form a
chain from $u_n$ to an interior cut whose computed value equals the cut as a number, hence formally, contradicting
Lemma~\ref{lem:chain}(ii).

\emph{Every interior cut is a divergence cut.} Follow a two-sided neighbourhood of an interior cut $\zeta$ backwards under $F$. If it
reaches the interior of $I$, at a point $\beta$, then $\beta$ is a cell boundary with divergence cut $\zeta$. If it first meets a discontinuity of
$F^{-1}$, a point $u_n$, the stretch from $u_n$ to $\zeta$ is a chain whose computed value is $\zeta$ as a number, hence formally,
excluded by Lemma~\ref{lem:chain}(ii). If it never
stops, every point on it lies in $\mathcal K$ (a point of $\mathcal O$ reaches $I$ backwards), which is finite, so the backward orbit
repeats without using the return, excluded by Lemma~\ref{lem:chain}(i). So $\kappa = 0$, and there are $m$ cells by
Proposition~\ref{prop:cutcount}(2).
\end{proof}

\begin{example}[The cells at $m = 4$, $e = 1.1$]\label{ex:cells}
The proof makes the cells effective: every cell endpoint is the first backward entry into $I$ of an interior cut
\textup{(}Proposition~\ref{prop:cutcount}(2)\textup{)}, reached by finitely many reflections $p \mapsto v_n - p$, so it is an explicit
integer combination of $u_0, \dots, u_m$. Table~\ref{tab:cells} lists the four cells of Figure~\ref{fig:partitions}: their ends, the number
of reflections up to and including the return, and the labels of the windows reflected in before it. Each label sequence is a
palindrome, so each of these beams is its own partner. Figure~\ref{fig:beams} draws them in $T$.
The return times are finite at each angle off $\mathcal E_m$, but not bounded in $e$. At $y_k$ the backward orbit of $u_1$ takes $6k$
steps through the interiors of windows, outside $I$, before it runs into $u_3$ (Remark~\ref{rem:countexc}); a finite orbit segment
moves continuously with the angle, so at nearby angles off $\mathcal E_m$ the cell boundary that this orbit reaches has an orbit of
more than $6k$ steps, and the cells next to it return after more than $6k$ reflections. As $y_k \to y_\infty$ ($e \to 1.309\ldots$),
the return times are unbounded near $y_\infty$.
\end{example}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig_beams.pdf}
\caption{The $m = 4$ staying beams at $e = 1.1$, one panel each, in the triangle $T$ ($O$ on the left, $L_1$ on the right): three
trajectories of each beam, launched perpendicularly from $L_1$ near both ends of the cell and at $30\%$ of it, up to their
perpendicular return ($4$, $8$, $10$, $6$ hits on $L_1$, Table~\ref{tab:cells}). The thick segment on $L_1$ is the cell, the dotted one
the staying part $(U_{e - 1}, 1)$. As each beam is its own partner, its middle trajectory meets a vertex; it is not drawn.}\label{fig:beams}
\end{figure}

\begin{table}[ht]
\centering\small
\caption{The cells of the staying part at $m = 4$, $e = 1.1$ \textup{(}Example~\ref{ex:cells}\textup{)}: $C_1$ begins at $u_4 \approx
0.1020$ and each cell begins where the previous one ends. Decimal values of the ends in brackets.}\label{tab:cells}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{llccl}
cell & right end & width & refl. & labels \\ \hline
$C_1$ & $-u_0 - u_1 + 2u_3 + u_4$ $[0.4791]$ & $0.3771$ & $4$ & $e\,2\,e$ \\
$C_2$ & $-u_0 - 2u_1 + u_2 + 2u_3 + u_4$ $[0.8566]$ & $0.3775$ & $8$ & $e\,2\,(e{+}2)\,4\,(e{+}2)\,2\,e$ \\
$C_3$ & $-3u_0 - 2u_1 + u_2 + 3u_3 + 2u_4$ $[0.9181]$ & $0.0615$ & $10$ & $e\,2\,(e{+}2)\,2\,e\,2\,(e{+}2)\,2\,e$ \\
$C_4$ & $u_0$ $[1]$ & $0.0819$ & $6$ & $e\,2\,(e{+}2)\,2\,e$
\end{tabular}
\end{table}

\begin{corollary}[No hidden cylinder in the first pair]\label{cor:cylinder}
Let $m \ge 1$ and $e \in (1, 2) \setminus \mathcal E_m$. Call the images of the normal to $L_1$ under the group generated by the
reflections in the sides of $T$ the \emph{directions perpendicular to $L_1$} \textup{(}one of the mirror classes of
\cite{MirA}\textup{)}; the hits on $L_1$ of a trajectory in these directions have incidences of the form of \S\ref{sec:setting}, with $k_0$ even \textup{(}as
$\pi = (2m + e)\alpha$\textup{)}. Such a triple at one hit is not unique: $(k_0 + 2, k_1 - 2, k_2 - 4m)$ gives the same incidence and other levels;
fixing it at one hit, \eqref{eq:steprule} gives the triples of the others, and we say the trajectory \emph{stays in the first pair from
some time on} if for some such choice its hits from some time on have levels $0$ and $1$. \textup{(}For a launch the choice is
$\psi_0 = 0$.\textup{)} Every billiard trajectory in the directions perpendicular to $L_1$ that meets no vertex and stays in the
first pair from some time on meets $L_1$ perpendicularly. In particular no periodic trajectory in these directions, and so
no periodic cylinder, lies in the first pair without meeting $L_1$ perpendicularly.
\end{corollary}

\begin{proof}
Take such a trajectory, after the time from which it stays in pair $0$, and suppose it does not meet $L_1$ perpendicularly there.
Its hits form a visit to pair $0$ that never ends (Lemma~\ref{lem:gate}): they reflect alternately in the lattices of $a = 0$ and $b = e
- 2$, each in the admissible window containing the moment (\S\ref{sec:setting}), with no exit at $b$ (the trajectory stays) and none at
$a$ (an exit at $a = 0$ is a perpendicular hit of $L_1$). In the notation of Lemma~\ref{lem:F}, the \emph{state} of a hit is its
moment together with the stage $O$ if it is fed to the lattice of $b$, and $E$ if it is fed to the lattice of $a$.

\emph{The states lie in $\mathcal D$, and form an $F$-orbit.} The admissible windows of each lattice tile an interval with top
$u_j$ (Lemma~\ref{lem:odd}), so every moment is below $u_j$. A positive moment fed to the lattice of $b$ below
$U_{e - 1} = u_m$ lies in the window of $b$ and would exit at $b$, since $c_b < 0$ (proof of Corollary~\ref{cor:panel}); so a stage-$O$ moment lies
in $L = (u_m, u_j)$, in some $O_h$. A positive moment fed to the lattice of $a$ lies in the window $(-1, 1)$ of $a$, which would
reflect it to a non-positive moment, an exit at $a$, or in some $E_h$, $h \ge 1$; so a stage-$E$ moment lies in $E_1 \cup \dots \cup E_j
\subset (u_0, u_j) \subset L$. Thus every state lies in $\mathcal D$, and not at a partition point, which would be a hit at a vertex.
The reflection in $O_h$ is the first rule of $F$ and that in $E_h$, $h \ge 1$, the second (Lemma~\ref{lem:odd}), so the states form a
forward $F$-orbit that never uses the return.

\emph{No periodic orbit.} An $F$-orbit that never uses the return is not periodic. Its steps alternate between the stages, so a
period would consist of $r \ge 1$ round trips from stage $O$, and these move $p$ by an element of $V$ that is formally non-zero
(Lemma~\ref{lem:chain}(i)). A period makes this displacement numerically zero, hence formally zero (Lemma~\ref{lem:alg}, as $e \notin
\mathcal E_m$). The states of a periodic trajectory repeat, so this proves the last sentence, without Theorem~\ref{thm:count}.

\emph{The general case.} By Theorem~\ref{thm:count} and its proof, $\mathcal D = \mathcal O \cup \mathcal K$ with $\mathcal K$ finite,
where $\mathcal O$ is the union of the images $F^i(C)$, $0 \le i < \tau(C)$, of the cells $C$ before their return time $\tau(C)$. If a
state $x$ of the trajectory lies in $\mathcal O$, then $x = F^i(s, O)$ with $s \in C$ and $0 \le i < \tau(C)$; as $F$ is a map, the later
states are $F^{i + 1}(s, O), F^{i + 2}(s, O), \dots$, and after $\tau(C) - i - 1$ further steps the orbit reflects in $E_0$ and uses the
return (Lemma~\ref{lem:F}), a perpendicular hit of $L_1$ --- excluded. So every state lies in the finite set $\mathcal K$, and the
forward orbit of the first state $x$ takes some value twice, $F^k(x) = F^l(x)$ with $k < l$. As $F$ is injective, $F^{l - k}(x) = x$: a
periodic orbit that never uses the return, excluded above.
\end{proof}

\begin{remark}[What is used; the exceptions]\label{rem:countexc}
The proof uses the angles only through the order \eqref{eq:interleave} and the absence of rational relations among $u_0, \dots, u_m$.
Some hypothesis is needed. For $k \ge 1$ let $y_k$ be the positive root of $k(8y^3 + 8y^2 - 6y - 4) + (4y^2 - 2y - 1)$; at
$\cos 2\alpha = y_k$ (so $m = 4$; $e$ decreases from $1.418\ldots$ at $k = 1$ to $1.309\ldots$ as $k \to \infty$) the triangle carries a periodic cylinder in the direction perpendicular to
$L_1$ that never meets $L_1$ perpendicularly, certified by exact arithmetic for $k \le 8$ \cite[\S5.3]{MirA}. For $1 \le k \le 12$ an
exact computation in $\Q(y_k)$ (Section~\ref{app:computer}) shows more. The backward orbits of the interior cuts $u_1$ and $u_3$ run
into each other after $6k + 1$ steps, before reaching $I$ --- the first of the two failures excluded in the proof of
Theorem~\ref{thm:count} --- while that of $u_0$ enters $I$; so the staying part has $2$ cells, not $4$
\textup{(}Proposition~\ref{prop:cutcount}(2)\textup{)}. And $F$ has an interval of points periodic of period $6k + 2$ whose orbits never
use the return, so no staying launch meets it: a cylinder of this kind inside the first pair, and the staying beams do not fill $\mathcal D$.
Figure~\ref{fig:exception} shows both at $k = 1$.
\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig_exception.pdf}
\caption{The exception at $\cos 2\alpha = y_1$ ($m = 4$, $e = 1.418\ldots$), drawn as Figure~\ref{fig:partitions}: the two cells on $I$
(coloured), the periodic interval of period $8$ (hatched, four pieces at each stage), and the backward orbit of $u_1$ (dots), which
runs into $u_3$ after six steps instead of entering $I$.}\label{fig:exception}
\end{figure}
The family is uniform in $k$: for $k \le 12$ the backward orbit of $u_1$ reflects in the windows $O_1E_2O_1E_1O_0E_1$, repeated $k$
times, each block moving the moment by $d := 2u_0 + 3u_1 - u_2 - 3u_3 - u_4$, and the collision with $u_3$ is the equation $kd = u_3 -
u_1$, which is $-2(y + 1)$ times the cubic defining $y_k$, with $y = \cos 2\alpha$. We conjecture that the staying part has $2$ cells
at every $y_k$; as the points of the orbit are affine in the block index, it would suffice to check the window conditions at the first
and the last block.

Exceptions are sparse, but not confined to this family. Numerically, among the $275$, $132$ and $74$ distinct values of $\cos 2\alpha$ in
the range that are rational with denominator at most $40$ or of the form $(p + q\sqrt d)/r$ with small integers, at $m = 3, 4, 5$, the
count drops at $3$, $2$ and $0$ of them, in two ways.
At $\cos 2\alpha = \frac7{10}$ and $\frac{\sqrt{13} - 1}4$ \textup{(}$m = 3$, one cell\textup{)} and $\frac{\sqrt{10}}4$ \textup{(}$m = 4$,
two cells\textup{)} two interior cuts are connected and $F$ has a periodic interval, as at $y_k$. At $\frac{3\sqrt3 - 1}6$ \textup{(}$m = 3$,
two cells\textup{)} the cut $u_2$ is connected to itself and nothing is trapped: a connection alone lowers the count, without a
cylinder. At $\frac{4 + 2\sqrt6}{11}$ \textup{(}$m = 4$, $e \approx 1.9995$\textup{)} $F$ has a periodic interval of period $8104$, and two
cut orbits do not reach $I$ within $5 \cdot 10^5$ steps. What the exceptional set is exactly is open.
\end{remark}


\section{Every pair}\label{sec:everypair}
The count extends to every pair. In this section $e \in (0, 2)$ and $M \ge 0$, and we call $e$ \emph{generic at pair $M$} if $Me,
(M + 1)e \notin 1 + 2\Z$ and $(2M + 1)e \notin \Z$; this excludes a countable set.

\subsection{The closed system of a pair}
Order the two gates of a pair as $(a, b)$ --- the oriented pair --- so that $d^* := (b - a) \bmod 2 \in (1, 2)$; exactly one order
works for $e$ generic at pair $M$. Put $b^* := a + d^*$ and
\[ k_M := \tfrac12(a + b^* - e). \]
At pair $0$ the oriented pair is $(0, e - 2)$ for $e > 1$ and $(e, 0)$ for $e < 1$.

\begin{lemma}[Integrality]\label{lem:integral}
$k_M \in \{-1, 0, 1\}$. The labels $a + 2h$ and $b^* + 2h$ are admissible if and only if $k_M + 2h \le m$, resp.\ $k_M + 2h + 1 \le
m$.
\end{lemma}

\begin{proof}
$a + b \equiv -Me + (M + 1)e = e$ and $b^* \equiv b \pmod 2$, so $k_M \in \Z$. From $a + b^* = 2k_M + e$ and $b^* = a + d^*$,
\[ a = k_M + \tfrac e2 - \tfrac{d^*}2, \qquad b^* = k_M + \tfrac e2 + \tfrac{d^*}2, \qquad \tfrac{d^*}2 \in (\tfrac12, 1). \]
So $k_M = a + \frac12(d^* - e) \in (-\frac32, 2)$, since $|a| < 1$ and $e \in (0, 2)$: $k_M \in \{-1, 0, 1\}$. With $\pi/2 = (m +
\frac e2)\alpha$, the label $a + 2h$ is admissible iff $k_M + 2h < m + \frac{d^*}2$, and as $k_M + 2h$ and $m$ are integers and
$\frac{d^*}2 \in (\frac12, 1)$ this is $k_M + 2h \le m$; the label $b^* + 2h$ is admissible iff $k_M + 2h < m - \frac{d^*}2$, i.e.\
$k_M + 2h \le m - 1$.
\end{proof}

Put
\[ A_h := U_{a + 2h + 1}, \qquad B_h := U_{b^* + 2h + 1}, \]
so that the window of the label $a + 2h$ is $(A_{h - 1}, A_h)$ and that of $b^* + 2h$ is $(B_{h - 1}, B_h)$. If $b > a$ then $b^* = b$;
if $b < a$ then $b^* = b + 2$, and the lattice $b + 2\N$ has one more window, that of $b$, below the window of $b^*$.

\begin{lemma}[The common top]\label{lem:top}
Let $e$ be generic at pair $M$, put $k := k_M$, suppose $m \ge k + 1$ \textup{(}automatic if $m \ge 2$\textup{)}, and
\[ j_a := \bigl\lfloor \tfrac12(m - k)\bigr\rfloor, \qquad j_b := \bigl\lfloor \tfrac12(m - k - 1)\bigr\rfloor. \]
\begin{enumerate}
\item The admissible labels of the two lattices are $a + 2h$, $0 \le h \le j_a$, and $b^* + 2h$, $0 \le h \le j_b$, together with $b$
if $b < a$.
\item The windows of the admissible labels of each lattice are non-empty and consecutive ones share an endpoint, so they tile an
interval. Its lower end is $U_{\gamma - 1} < 0$, $\gamma$ the gate of the lattice, and its upper end is the same for both lattices:
\[ T := A_{j_a} = B_{j_b} > 0. \]
\item Every moment of an orbit of $\mathcal W(a, b)$ lies below $T$ and is reflected only in admissible windows, and the orbit exits
only in the window of $a$ or of $b$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) is Lemma~\ref{lem:integral}, since $m \ge k + 1$ makes $j_a, j_b \ge 0$, and the label $b$ has $|b| < 1$. (2) The window of an
admissible label $\ell$ is $(U_{\ell - 1}, U_{\ell + 1})$, non-empty as $U_{\ell + 1} - U_{\ell - 1} = 2\cos(\ell\alpha) > 0$ by
\eqref{eq:sign}, and the windows of $\ell$ and $\ell + 2$ share the endpoint $U_{\ell + 1}$. The gate window has lower end $U_{\gamma -
1} < 0$, as $|\gamma| < 1$. For the tops, put $x := a + 2j_a + 1$ and $x' := b^* + 2j_b + 1$. By the proof of Lemma~\ref{lem:integral},
$\frac12(a + b^*) = k + \frac e2$, and $j_a + j_b = m - k - 1$ for either parity of $m - k$; so $\frac12(x + x') = m + \frac e2$, and
$(m + \frac e2)\alpha = \frac\pi2$. By \eqref{eq:sign}, $A_{j_a} - B_{j_b} = U_x - U_{x'}$ has the factor $\cos(\frac\pi2) = 0$. Finally
$0 < x\alpha < (m + \frac e2 + 1)\alpha < \pi$, so $T > 0$.

(3) An arrival lies in a gate window, whose positive part is below $T$ by (2). So does an entry at a gate $\gamma$: by
Lemma~\ref{lem:gate} the neighbouring pair exits with a moment $q \le 0$ in the window of its gate $-\gamma$, and $-q \in [0, -U_{-\gamma - 1}) =
[0, U_{\gamma + 1})$. A moment $p \in (0, T)$, unless it is an endpoint, lies in exactly one admissible window of the other lattice by (2); its reflection $p \mapsto c_\ell - p$ maps the
window onto itself (Lemma~\ref{lem:window}), so the next moment lies in it, below $T$. It is non-positive only if the window
contains $0$, i.e.\ only in a gate window.
\end{proof}

\begin{remark}[Why the tops meet]
The tops meet because $\frac12(a + b^*) - \frac e2 = k_M$ is an integer, i.e.\ because $a_M + b_M \equiv e \pmod 2$, which holds since the
gates are generated by the rotation by $e$ (Lemma~\ref{lem:gate}). For a pair system whose gates are not so related the tops
differ (numerically, on $1137$ of $1138$ random gate pairs), and an orbit can then reach an inadmissible window. As $\alpha \to 0$ the top $T
\approx 1/\sin\alpha$ recedes to infinity.
\end{remark}

At pair $0$ with $e \in (1, 2)$ the oriented pair is $(0, e - 2)$, $k_M = 0$, and Lemma~\ref{lem:top} is the tiling of
Lemma~\ref{lem:odd}, with $T = u_j$.

\subsection{The transit map}
In this subsection we use the gates $a_M$, $b_M$ themselves rather
than the oriented pair, and write $\mathcal L_\gamma := \gamma + 2\N$ for the lattice of labels of gate $\gamma$. For a gate $\gamma$ put
\[ I_\gamma := (\max(0, c_\gamma),\ U_{\gamma + 1}). \]

\begin{lemma}[Entry arcs]\label{lem:entry}
A positive moment $p$ in the window of a gate $\gamma$ exits there if and only if $p \in I_\gamma$, and then the neighbouring pair receives
$p - c_\gamma \in I_{-\gamma}$. So every moment entering pair $M$ at its gate $\gamma$ lies in $I_\gamma$.
\end{lemma}

\begin{proof}
As $|\gamma| < 1$, the window of $\gamma$ is $(U_{\gamma - 1}, U_{\gamma + 1})$ with $U_{\gamma - 1} < 0$, and the reflection is $p \mapsto c_\gamma - p$, which is
non-positive exactly when $p \ge c_\gamma$. The exit value $c_\gamma - p$ lies in $(U_{\gamma - 1}, \min(0, c_\gamma)]$, and by Lemma~\ref{lem:gate} the
neighbour receives its negative, which lies in $[\max(0, c_{-\gamma}), U_{1 - \gamma}) = \overline{I_{-\gamma}}$, as $c_{-\gamma} = -c_\gamma$; the endpoint
$\max(0, c_{-\gamma})$ is a single moment. The gates of the neighbour are $-\gamma$ (Lemma~\ref{lem:gate}: $b_M = -a_{M + 1}$).
\end{proof}

The \emph{transit map} of pair $M$ takes an entry $p \in I_\gamma$, read as just reflected in the window of $\gamma$, through $\mathcal W(a_M, b_M)$ to
its exit. A \emph{transit cell} is a maximal open subinterval of $I_{a_M}$ or of $I_{b_M}$ on which the windows reflected in up to the
exit are constant. At pair $0$ with $e \in (1, 2)$, $I_{a_0} = (0, 1)$ is the leg.

\begin{proposition}[The count at every pair]\label{prop:everypair}
Let $m \ge 2$, let $e$ be generic at pair $M$, and suppose $\cos 2\alpha$ is not algebraic of degree $\le (M + 1)(m + 1) - 1$. Then every
entry of pair $M$ off a finite set exits, and the transit map of pair $M$ has exactly
\[ \bigl\lfloor (M + 1)(m + \tfrac e2)\bigr\rfloor - \bigl\lfloor M(m + \tfrac e2)\bigr\rfloor + 2 \]
cells.
\end{proposition}

The count is $2$ plus the number of interior cuts, which is the number of integers $n$ with $M\pi < 2n\alpha \le (M + 1)\pi$, as
$2n\alpha/\pi = n/(m + \frac e2)$.

\begin{proof}
The proof runs as that of part (1), with three changes, each made explicit below: the symbols are $u_{N_0 - 1}, \dots, u_{N_1}$
instead of $u_{-1}, \dots, u_m$, and the common top is a single symbol $u_c$ in place of $u_j$; a stage may have a two-term cut,
$\varepsilon v_{N_0}$ or $\varepsilon v_{N_1}$; and the exit set $I$ has two components instead of one, so the count is the number of
interior cuts plus $2$ instead of plus $1$.

\emph{Symbols.} Write $Me = 2q_0 + \rho$ and $(M + 1)e = 2q_1 + \rho'$ with $\rho, \rho' \in (-1, 1)$, so that $a_M = -\rho$ and $b_M = \rho'$,
and put $N_0 := mM + q_0$, $N_1 := m(M + 1) + q_1$ and $\varepsilon := (-1)^M$. Since $e\alpha = \pi - 2m\alpha$, $(a_M + 2h + 1)\alpha = -M\pi
+ (2(N_0 + h) + 1)\alpha$ and $(b_M + 2h + 1)\alpha = (M + 1)\pi - (2(N_1 - 1 - h) + 1)\alpha$, so for every integer $h$
\[ U_{a_M + 2h + 1} = \varepsilon u_{N_0 + h}, \qquad U_{b_M + 2h + 1} = \varepsilon u_{N_1 - 1 - h}, \]
with $u_n := U_{2n + 1}$. The windows of $\mathcal L_{a_M}$ are bounded by the $\varepsilon u_n$ with $n$ increasing from $N_0 - 1$, and
their centres are $\varepsilon v_K$, $v_K := u_{K - 1} + u_K$, $K \ge N_0$; those of $\mathcal L_{b_M}$ by the $\varepsilon u_n$ with $n$ decreasing from
$N_1$, with centres $\varepsilon v_J$, $J \le N_1$. In particular $c_{a_M} = \varepsilon v_{N_0}$ and $c_{b_M} = \varepsilon v_{N_1}$.

\emph{The closed system.} By Lemma~\ref{lem:top}, applied to the oriented pair, which is $(a_M, b_M)$ or $(b_M, a_M)$, every orbit
of $\mathcal W(a_M, b_M)$ reflects only in admissible windows, below the common top $T$ of the two lattices, and the positive parts of
the admissible windows of each lattice tile $(0, T)$. Let $\mathcal D := (0, T) \times \{a_M, b_M\}$, the second
entry naming the lattice that reflects next, and let $F$ reflect $(p, \gamma)$ in the window of $\mathcal L_\gamma$ containing $p$, except that
$(p, \gamma) \mapsto (p, \gamma')$ on $I_\gamma$, where $\gamma'$ is the other gate. In the window of $\gamma$ the part $(0, c_\gamma)$, if $c_\gamma > 0$, is mapped onto
itself and $I_\gamma$ is the rest; so $F$ is a bijection of $\mathcal D$ off finitely many points, each piece mapped isometrically onto
itself at the other stage, and it preserves Lebesgue measure. By Lemma~\ref{lem:entry} the transit orbit of an entry $p \in I_\gamma$ is
the $F$-orbit of $(p, \gamma')$ until its first return to $I := (I_{a_M} \times \{b_M\}) \cup (I_{b_M} \times \{a_M\})$, and $I$ is entered only
through the passing rule, since a reflection lands in its own window and the reflected part of a gate window is $(0, c_\gamma)$.

\emph{Cuts.} The proof of Proposition~\ref{prop:cutcount} applies: almost every point of $I$ returns, each component of the
complement in $I$ of the first backward entries of the cuts returns as a whole, so every entry off a finite set exits; distinct cell
boundaries have distinct divergence cuts; and as $I$ has two components the number of cells is $\#\{\text{interior cuts}\} -
\kappa + 2$, with $\kappa$ as there. The degree hypothesis makes $u_0, \dots, u_{(M + 1)(m + 1) - 1}$ linearly independent over
$\Q$ (Lemma~\ref{lem:alg}), and every symbol used lies in that range. In bulk, $2q_0 = Me - \rho > -1$ gives $q_0 \ge 0$, so $N_0 \ge 0$,
and $2q_1 = (M + 1)e - \rho' < 2M + 3$ gives $q_1 \le M + 1$, so $N_1 - 1 \le (M + 1)(m + 1) - 1$; the end symbols $u_{N_0 - 1}$ and $u_{N_1}$ enter only through the
gate centres $\varepsilon v_{N_0}$ and $\varepsilon v_{N_1}$, which are used only if $a_M > 0$, resp.\ $b_M > 0$; $a_M > 0$ is impossible at
$M = 0$, and $N_0 - 1 \ge m - 1$ for $M \ge 1$; and $b_M = \rho' > 0$ gives $2q_1 < (M + 1)e < 2(M + 1)$, so $q_1 \le M$ and $N_1 \le
(M + 1)(m + 1) - 1$. So the common top $T$, which is a symbol $\varepsilon u_n$ in each lattice, is a
single symbol $\varepsilon u_c$ (two symbols equal as numbers are equal, by independence), $\mathcal L_{a_M}$ uses the indices $[N_0 - 1, c]$ and $\mathcal L_{b_M}$ the indices $[c, N_1]$, and the
interior cuts are, at stage $a_M$, the $\varepsilon u_n$ with $N_0 \le n \le c - 1$ and $\varepsilon v_{N_0}$ if $a_M > 0$, and at stage
$b_M$, the $\varepsilon u_n$ with $c + 1 \le n \le N_1 - 1$ and $\varepsilon v_{N_1}$ if $b_M > 0$. Moreover $\rho' \ne 0$: otherwise $e =
2q_1/(M + 1)$ and $2\alpha = (M + 1)\pi/((M + 1)m + q_1)$, so $\cos 2\alpha$ would have degree at most $(M + 1)m + M$. Hence there are
\begin{align*} N_1 - N_0 - 1 + [\rho < 0] + [\rho' > 0] &= m + q_1 - q_0 - [\rho' < 0] + [\rho < 0] \\ &= m + \bigl\lfloor \tfrac{(M + 1)e}2\bigr\rfloor -
\bigl\lfloor \tfrac{Me}2\bigr\rfloor \end{align*}
interior cuts, which is $\lfloor (M + 1)(m + \frac e2)\rfloor - \lfloor M(m + \frac e2)\rfloor$.

\emph{$\kappa = 0$.} Write points as $p = \varepsilon x$; then every step is $x \mapsto v - x$, every centre and every cut is a
non-negative combination of the $u_n$, the steps at stage $a_M$ use centres supported in $[N_0 - 1, c]$ and those at stage $b_M$
centres supported in $[c, N_1]$. The proof of Lemma~\ref{lem:chain} then applies with $[N_0 - 1, c - 1]$ and $[c + 1, N_1]$ in place
of $[0, j - 1]$ and $[j + 1, m]$. In (i) a round trip moves $x$ by a displacement whose coefficients on the far block are $\ge 0$ and
sum to $\ge 1$. In (ii) the start of a chain is a cut, so a non-negative combination, which is all the four cases use, and the end
may be a two-term cut: for $\varepsilon v_{N_0}$, resp.\ $\varepsilon v_{N_1}$, compare the coefficients on $u_{N_0 - 1}$, resp.\ $u_{N_1}$,
instead of on the cut itself. The cuts of the two stages are formally distinct, so a chain has at least one step. Now the proof of
Theorem~\ref{thm:count} gives $\kappa = 0$, with two remarks: a component of the interior of $\mathcal K$ whose left end is $0$ has
its right end in $(0, T)$; and no walk in that proof passes the passing rule, which acts only on the exit sets, whose images lie
in $I$.
\end{proof}

\begin{remark}[Pair $0$]\label{rem:everypair}
At pair $0$ with $e \in (1, 2)$ the count is $m + 2$: the $m$ cells of Theorem~\ref{thm:count}, the launches $(0, U_{e - 1})$, which
leave pair $0$ at once (Corollary~\ref{cor:panel}), and one cell of entries from pair $1$. The degree hypothesis cannot be dropped:
the exceptions of Remark~\ref{rem:countexc} already occur at pair $0$, and at $m = 5$, $e = \frac23$, $M = 2$ (generic, but $3e \in 2\Z$, so
$\rho' = 0$ and $\cos 2\alpha$ has low degree) the number of interior cuts is one less than $m + \lfloor 3e/2\rfloor - \lfloor 2e/2\rfloor$. We do not know whether
genericity can be dropped.
\end{remark}

\section{Computations}\label{app:computer}
No computation enters a proof. Two remarks, a paragraph of Section~\ref{sec:intro} and Table~\ref{tab:cells} report computations.
\begin{enumerate}
\item \emph{Remark~\ref{rem:countexc}.} At $\cos 2\alpha = y_k$, $1 \le k \le 12$, the program finds $y_k$ as a root of the cubic,
sets up the map $F$ of Lemma~\ref{lem:F} and iterates it in $40$-digit arithmetic, treating two numbers as equal within $10^{-25}$.
It counts the cells in two independent ways: by following each interior cut backwards under $F$ until it enters $I$, meets a
discontinuity, or returns to itself, and taking one more than the number that enter $I$ (Proposition~\ref{prop:cutcount}(2)); and by
following $2000$ equally spaced launches to the return and counting the runs of equal window sequences. It finds the invariant set
by following $1000$ points of each stage backwards, and reads off its period. Both counts give $2$ at every $k$, the invariant set
has period $6k + 2$, and its share of $L \times \{O\}$ is between $14\%$ and $16\%$. As a control, the same program at the generic angles $(m, e) =
(1, 1.41)$, $(2, 1.6)$, $(4, 1.4)$, $(4, 1.6)$, $(3, 1.37)$, $(5, 1.21)$, $(6, 1.83)$ finds $m$ cells by both counts and no invariant set.

A second program makes this exact. Every point met from a cut is an integer combination of $u_0, \dots, u_4$, and $u_n = 1 +
2\sum_{i \le n} T_i(\cos 2\alpha)$, so each identity and each sign is that of a polynomial in $y = \cos 2\alpha$ at the root $y_k$ of $Q_k(y)
= 8ky^3 + (8k + 4)y^2 - (6k + 2)y - (4k + 1)$, which is irreducible over $\Q$ (checked for each $k$). Reduced modulo $Q_k$, such a
polynomial has degree at most $2$, so it vanishes at $y_k$ only if it is zero. Along each backward cut orbit the program checks
that every distance from the point to an end of its window reduces to a non-zero polynomial, and reads its sign in $40$-digit
arithmetic, where the smallest of these distances is at least $10^{-2}$; at the end of the orbits of $u_1$ and $u_3$ the difference
from the cut reached reduces to $0$. For the periodic interval it checks that the displacement after $6k + 2$ steps reduces to $0$ and
that no step is the return.
\item \emph{Table~\ref{tab:cells}.} The program follows each interior cut backwards under $F$ at $m = 4$, $e = 1.1$, tracking the point
exactly as an integer combination of $u_0, \dots, u_4$ until it enters $I$, and evaluates the combinations in $40$-digit arithmetic;
for each cell it follows nine interior launches to the return and checks that they reflect in the same windows.
\item \emph{The sharpness scan in Remark~\ref{rem:countexc}.} At $m = 3, 4, 5$ the program takes $\cos 2\alpha = p/r$, $r \le 40$, and
$(p + q\sqrt d)/r$ with $d \in \{2, 3, 5, 6, 7, 10, 11, 13\}$, $|p| \le 12$, $1 \le |q| \le 3$, $r \le 12$, in the range of $e \in (1, 2)$,
and counts the cells by the backward cut orbits as in item 1, in $40$-digit arithmetic, each orbit capped at $2 \cdot 10^4$ steps and
a capped orbit re-run to $5 \cdot 10^5$. The count drops at $\cos 2\alpha = \frac7{10}$, $\frac{\sqrt{13} - 1}4$, $\frac{3\sqrt3 - 1}6$
\textup{(}$m = 3$\textup{)}, $\frac{\sqrt{10}}4$ and $\frac{4 + 2\sqrt6}{11}$ \textup{(}$m = 4$\textup{)}; at $\frac{3\sqrt{10} - 1}{10}$ and
$\frac{5 + \sqrt7}9$ \textup{(}$m = 5$\textup{)} the capped cut orbits reach $I$ after $55\,141$ and $69\,325$ steps, and the count is $5$.
For each drop the program records how each cut orbit ends and the trapped set: the points of a grid of $1000$ in $L \times \{O\}$
whose backward orbit does not reach $I$ within $3000$ steps, re-checked at $5 \cdot 10^4$ steps on a grid of $101$.
\item \emph{The $y_k$ words in Remark~\ref{rem:countexc}.} At $k \le 12$ the same program records the windows of the backward orbits of
$u_1$ and $u_3$ and of one period of the periodic interval, and finds them to be $(O_1E_2O_1E_1O_0E_1)^k$, its reversal to the power $k$, and
$(E_1O_0E_1O_1E_2O_1)^kE_2O_1$ up to rotation; the identity $kd + u_1 - u_3 = -2(y + 1)(k(8y^3 + 8y^2 - 6y - 4) + 4y^2 - 2y - 1)$ is
checked symbolically.
\item \emph{The lower half in Section~\ref{sec:intro}.} At each $m = 2, \dots, 8$ and each of the ten values $e = 0.05, 0.15,
\dots, 0.95$, the program traces a grid of $16\,000$ leg launches through pair $0$ in the windows of Lemma~\ref{lem:window}, with
gates $0$ and $e$, and counts the runs of constant window word, by exit (the return or pair $1$). A grid of $4000$ gives the same
counts at $69$ of the $70$ points; at the last one, $m = 8$ and $e = 0.65$, a grid of $64\,000$ confirms the count of $16\,000$.
Every point has exactly one leak cell.
\item \emph{The remark after Lemma~\ref{lem:top}.} For $m = 3, \dots, 40$ and $30$ values of $e$ drawn uniformly from $(0, 2)$ at
each, the program draws two gates uniformly from $(-1, 1)$, orders them as in Section~\ref{sec:everypair}, and compares the tops
$U_{a + 2j_a + 1}$ and $U_{b^* + 2j_b + 1}$ of Lemma~\ref{lem:top}; they differ by more than $10^{-6}$ on $1137$ of the $1138$ systems
kept, the $2$ others of the $1140$ drawn having $(b - a) \bmod 2$ within $10^{-3}$ of $1$, where the order is numerically ambiguous.
\end{enumerate}
Figure~\ref{fig:partitions} is drawn from Lemmas~\ref{lem:odd} and~\ref{lem:F} by the first count of item 1.
Figures~\ref{fig:chains} and~\ref{fig:exception} are drawn the same way; Figure~\ref{fig:beams} by a plain billiard tracer in $T$,
whose numbers of hits on $L_1$ up to the return agree with Table~\ref{tab:cells}.
The programs, with a runner that checks every printed value, are deposited at \url{https://github.com/josh-boorstein/billiards},
directory \texttt{beam\_panels/}, release v1.13, archived at Zenodo as \href{https://doi.org/10.5281/zenodo.25617848}{doi:10.5281/zenodo.25617848}.

\section*{Use of AI}
This paper --- its text and its proofs --- was drafted by an AI system (Claude, Anthropic) working under the author's
direction, and checked by independent AI review passes. The measured statements are done by code deposited with the paper and enter
no proof. The author takes responsibility for its content.

\end{document}